\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,booktabs,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Exterior contraction and one extra form in the Alon--Jaeger--Tarsi problem},
 pdfauthor={Nazeeh Abdul-Hadi}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\F}{\mathbb F}
\newcommand{\E}{\mathcal E}
\newcommand{\spn}[1]{\langle #1\rangle}
\DeclareMathOperator{\GL}{GL}

\DeclareMathOperator{\PG}{PG}
\begin{document}

\title[Exterior contraction and one extra form]{Exterior contraction and one extra form in the Alon--Jaeger--Tarsi problem}
\author{Nazeeh Abdul-Hadi}
\date{December 20, 2026}

\begin{abstract}
Over the field of five elements, two independent lists
of linear forms and one further nonzero form have a
common nonzero evaluation through rank twenty. We also
prove avoidance for twenty-three forms in rank ten and
thirty-two in rank fifteen, provided each proper subspace
contains at most twice its dimension in forms. At the
rank bound for the independent-face complex of Wu and Peng,
a nonzero class admits an exterior contraction at a member
of any chosen basis. This reduces a rank-ten obstruction
to an incidence problem on nineteen points. We prove the
needed rank-four bound by detecting a quadratic on a
quadrangle and enumerating its possible extensions.
\end{abstract}
\maketitle

\section{Introduction}
The Alon--Jaeger--Tarsi conjecture asks whether every
invertible matrix over a finite field of size at least
four takes some vector with no zero coordinates to
another such vector. This is a problem about the list
of coordinate forms and matrix rows. We prove the
following statement with additional forms.

\begin{theorem}\label{main}
Let $M$ be a finite list of nonzero linear forms spanning a
space $V$ of dimension $n$ over $\F_5$. Count all labels
with multiplicity. Some evaluation is nonzero on every
member of $M$ in each of the following cases.
\begin{enumerate}
\item $n=10$, $|M|=23$, and every proper subspace of
dimension $r$ contains at most $2r$ labels.
\item $n=15$, $|M|=32$, with the same bound on proper
subspaces.
\item $n\le20$ and every subspace, including $V$, contains
at most $2r+1$ labels in dimension $r$.
\end{enumerate}
\end{theorem}

In particular in the third case take $A\in\GL_n(\F_5)$
and any nonzero row $b$. On the two bases of coordinate
forms and rows of $A$ together with $b$, the hypothesis
holds subspace by subspace. Thus some $x$ has $bx\ne0$
and both $x$ and $Ax$ nowhere zero. More generally the
third hypothesis is equivalent to partition into two
independent lists and at most one additional form, by
matroid partition \cite{Ed}.

Alon and Tarsi \cite{AT} proved the matrix conjecture
over nonprime fields. For prime fields see Nagy and
Pach \cite{NP}, Peng and Wu \cite{PW}, and the results
for primes at least seven in \cite{Seven,WP}. At five see
TCSExam \cite{TCS}, Oli Research \cite{Oli} and SII MathRSI
\cite{RSI}. We use the bounded-rank results in
\cite{Small,Supports,Proj,Coll,Fibr,Piv,Res,Inc}.
The three respective endpoints in \cite{Res} were nine,
fourteen and nineteen. For the matrix problem without
the extra form, \cite{Inc} gives the affine assertion
through order twenty-four.

Section~\ref{ext} studies the independent-face complex of
Wu and Peng. When cohomological, polynomial and exterior
degrees sum to the rank, nonzero classes can be detected
by contracting in the exterior factor. We also keep track
of the residue of a fixed class under deletion. In rank
six we use this to force three lines through every point.
Projecting away from one of these lines yields a rank-four
calculation, where a nontrivial class must be visible on
a set of just five points. The calculation rules out
the required incidences. This settles the last case in
rank ten. For the two larger ranks we control projections
using two groups supporting a word of weight eight.
The last triangle in rank fifteen is analyzed by extracting
quadratic terms on the planes through it.

\subsection{Notation and inputs}
We regard the forms as vectors in their span. A
\emph{witness} is a functional on this span nonzero on
every label. It comes from evaluation by finite-dimensional
duality, extending first to the full space of forms if
necessary. A list without a witness is \emph{blocking}.
Let $M(S)$ be the labels in $S\le V$. Write
$\delta(S)=2\dim S-|M(S)|$ for the slack and call
$-\delta(S)$ the surplus. The total surplus is computed
on the ambient space. For a blocking list of rank $n$
and length $2n+b$ with nonpositive proper surplus,
write $M\in\mathcal C_b(n)$. Write $\E(n)$ for the
third statement through rank $n$.

An evaluation word records the values of a functional
on the list. The minimum weight of a nonzero word
is $d_1$. Write $d_j$ for the smallest size of the union
of supports of a $j$-dimensional evaluation subcode.
A pencil is such a subcode of dimension two.
Girth is the minimum weight of a nonzero relation on
the labels. We use the Griesmer bound
$d_j\ge\sum_{i=0}^{j-1}\lceil d_1/5^i\rceil$
as in \cite[Section~2]{Proj}. Point, line and plane
in projective space have vector ranks one, two and three,
respectively. Contractions mean projections to quotients.

For affine avoidance each label forbids one value.
After solving locally on $S$, extend the functional
arbitrarily and correct in the annihilator of $S$.
Each outside label gives one affine exclusion there.
The surplus on a subspace of the quotient with preimage
$F$ is $\delta(S)-\delta(F)$. In particular a witness
on a space of maximum surplus extends when affine
avoidance holds at nonpositive surplus. To homogenize
affine exclusions $f(v)\ne b_v$, adjoin a label $z$
and replace each label by $v-b_v z$. A witness rescales
to value one on $z$.

We use the following earlier results.
\begin{enumerate}
\item At nonpositive maximum surplus, affine avoidance
holds through rank twenty-four by matroid partition,
completion to bases and \cite[Theorem~1.1]{Inc}.
Also $\E(19)$ holds by \cite{Res}.
\item The \emph{surplus test} gives homogeneous avoidance
in rank at most nineteen and maximum surplus at most
two if every space attaining two has dimension one or
dimension three through fourteen. This follows from
\cite[Lemma~3.1]{Proj} and the exclusions of
$\mathcal C_2(j)$ in \cite{Small,Proj,Res}. Section~\ref{last15}
extends the endpoint fourteen to fifteen.
\item By \emph{recognition} \cite[Lemma~9.1]{Small},
a blocking list in rank five through ten of total surplus
three and proper surplus at most two, with proper equality
only above dimension two, belongs to $\mathcal C_3$
in that rank. These classes are empty through rank
nine in the indicated range by \cite{Small,Res}.
\end{enumerate}

\section{Exterior contraction at the rank bound}\label{ext}

We work over a field and use the complex of Wu and Peng
\cite[Section~3]{WP} with all label weights one. For an ordered
list $A$ of nonzero vectors in $L$, put
\[
 C_{d,x}^j(A)=
 \bigoplus_{\substack{I\subset A,\ |I|=j\\ I\ {\rm independent}}}
 \mathrm{Sym}^d(L/W_I)\otimes\bigwedge^x(L/W_I),\qquad
 W_I=\spn I.
\]
Here subsets are of labels, including when two vectors are
parallel. The differential adds one label by restriction, with the
usual simplicial sign. The empty face occurs in degree zero.
We use zero for negative indices. We write $H^e_{d,x}(A)$ for
its cohomology, indicating the ambient space when needed.
For contraction $A/I$ work in $L/W_I$, removing all zero images
and retaining all other labels, including parallel copies.

\begin{lemma}\label{rank}
If $A$ spans $L$ of dimension $r$, then
$H^e_{d,x}(A)=0$ for $e+d+x<r$.
\end{lemma}
\begin{proof}
On a basis the complex splits over monomials and basis wedges.
Each contributes the augmented simplex on the indices used by
neither factor. Thus there is no positive cohomology, and
degree zero requires $d+x\ge r$. To pass to a spanning list,
delete a noncoloop $j$. The kernel of restriction to $A-j$
consists of faces containing $j$ and is the complex on $A/j$
shifted up one place, with the corresponding sign. The assertion
follows by induction on the length, since $A/j$ spans rank $r-1$.
In particular, for $e+d+x=r$ the inclusion induces an injection
\[
        H^{e-1}_{d,x}(A/j)\longrightarrow H^e_{d,x}(A)
\]
by vanishing in degree $e-1$ on $A-j$.
\end{proof}

For a pivot $i$, the kernel model $K_i$ of \cite[Section~3]{WP}
consists of cochains zero on faces containing $i$ and restricting
to zero on adjoining $i$ whenever the enlarged face is independent.
Its inclusion is a quasi-isomorphism. Indeed restriction from
faces of $A-i$ to the corresponding faces with $i$ added is
degreewise surjective. The quotient by $K_i$ is the cone of an
identity map. This argument also works with parallel copies of $i$.
For $x>0$ there is a cochain map
\[
 K_i\longrightarrow C_{d,x-1}(A/i).
\]
On a face independent together with $i$, first reduce the
polynomial modulo $i$. The exterior factor now contains $i$.
Remove this factor by the inverse of wedging lifts on the left
with $i$. This is well defined by taking a basis starting with
the image of $i$ and commutes with restriction. The other faces
are discarded. Denote the resulting map on cohomology by $E_i$.

\begin{theorem}\label{exterior}
Let $A$ span $L$ and $e+d+x=r$ with $x>0$.
For any basis $B$ chosen from $A$ and any nonzero
$\alpha\in H^e_{d,x}(A)$ there are at least $x$ labels $i\in B$
with $E_i\alpha\ne0$.
\end{theorem}
\begin{proof}
On a basis only degree zero need be considered. Every
monomial times wedge that occurs in a class uses every
basis label exactly once across the two factors. For any
one of its $x$ wedge labels, $E_i$ retains this term and
no other term gives the same image up to sign.

Induct on the length and take $j$ outside $B$. If the
restriction of $\alpha$ to $A-j$ is nonzero, apply induction
there. Restriction commutes with $E_i$ by the kernel
description, even if $j$ is parallel to $i$. Otherwise
$\alpha$ comes from a nonzero class
$\beta\in H^{e-1}_{d,x}(A/j)$. Choose a basis of $A/j$
among the surviving images of $B$ and apply induction to
$\beta$. For each resulting $i$ the labels $i,j$ are
independent. The maps $E_i$ commute up to sign with the
inclusions on faces containing $j$. Indeed choose the
representative of $\beta$ in the kernel model for the image
of $i$, and put it on the faces containing $j$, zero elsewhere.
This gives a representative in $K_i$, and the two polynomial
and exterior operations agree on the common quotients.
The inclusion on the target induces an injection
\[
      H^{e-1}_{d,x-1}(A/\{i,j\})\hookrightarrow
      H^e_{d,x-1}(A/i).
\]
This is Lemma~\ref{rank}, since deleting $j$ from $A/i$
still leaves a spanning list. Therefore each of the $x$
nonzero images obtained on $A/j$ gives a nonzero image on $A$.
\end{proof}

\subsection{A residue with no exterior factor}
We give the part of the pivot argument needed to track one class
through several deletions. Take $x=0$ and a simple spanning
list, and fix $i$. Let $X_d=C_{d,0}(A-i)$, and let $N_d$
be its subcomplex on faces spanning $i$. Each of these faces
has a unique minimal subset $I$ spanning $i$, by independence.
Its size is at least two, and it does not change on independent
enlargement. Thus
\[
 H^j(N_d)=\bigoplus_I H^{j-|I|}_{d,0}(A/I).
\]
The complexes on the right use all labels with nonzero
image. The pivot projects to zero.

On a face not spanning $i$, divisibility by $i$ is exactly
the condition for membership in $K_i$. Division there gives
$K_i/N_d\simeq X_{d-1}/N_{d-1}$. The map
\begin{equation}\label{resmap}
 H^e_{d,0}(A)\longrightarrow
 H^e(X_{d-1}/N_{d-1})\longrightarrow H^{e+1}(N_{d-1})
\end{equation}
uses the quotient, division and the connecting homomorphism.
It is injective when $H^e(N_d)=H^e(X_{d-1})=0$.
For $e+d=r$ the second vanishing holds if $i$ is not a
coloop, by Lemma~\ref{rank}. Both arrows are natural for
deletions away from $i$. In particular, deleting a label
from $I$ removes its whole component from the target.
These statements follow directly from restriction of cochains
and the two short exact sequences. They are the polynomial
pivot alternatives of \cite{WP}, with the class retained.

\section{The case of rank six}\label{ranksix}
From now on the field is $\F_5$. Consider a spanning list in rank six with at most nineteen
labels, minimum evaluation weight at least eight and minimum
pencil support at least eleven. In this section $H^e_d$
denotes $H^e_{d,0}$. For clarity all dimensions refer to
vector spaces. We use a point for rank one, a line for rank
two and a plane for rank three. We keep the original number
of labels as a weight at each point, also after contraction.
Recording multiplicities separately causes no problem in applying
a vanishing test on an expanded list. Indeed, collapsing
parallel copies to their retained representatives preserves
spans and is injective on each independent face. Pullback with
the induced orientation sign gives a cochain section of deletion.
Thus a nonzero class on the simpler list lifts to a nonzero
class on the expanded list. A contraction preserves the lower bounds on supports, since
the new evaluation code comes from a subspace of the old one.
Deleting $b$ individual labels reduces either bound by at most
$b$. The support minimum $d_j$ in dimension $j$ satisfies
$d_{j+1}\ge d_j+1$, by imposing a zero at a used position.

\begin{lemma}\label{aux}
\begin{enumerate}
\item In rank $d$, nonzero $H^0_d$ requires exactly $d$
distinct directions. In particular the length is at least
$d$ times the minimum evaluation weight.
\item In rank three with minimum weight $D\ge6$, nonzero
$H^1_2$ requires length at least $2D$.
\item In rank four with minimum weight $D\ge6$, length
at most $2D+2$ and pencil support at least $D+3$,
we have $H^1_3=0$.
\item In rank five with minimum weight at least $D$,
pencil support at least $D+3$ and either $(D,N)=(8,18)$
or $(7,17)$ as lower and upper bounds for weight and length,
we have $H^2_3=0$ in the first case. In the second case
nonvanishing requires seventeen distinct points of weight one.
\end{enumerate}
\end{lemma}
\begin{proof}
In degree zero an ordinary polynomial must be divisible
by each distinct factor, proving the first assertion.
For the second assume length less than $2D$. A parallel copy
can be removed by restriction, since contraction of that
point has vanishing $H^0_2$ by the first assertion. We keep
the multiplicity as weight. There can be no decomposition
of the set into two lines, since each would miss weight
at least $D$. The proof of \cite[Lemma~3.3]{Res} applies.
To recall it, choose four points $i,a,b,c$ with $i=a+b+c$
after scaling. These exist since otherwise, relative to a
basis, every extra point is on a side and two different
sides would give a quadrangle. Normalize the cocycle to
zero at $i$, then divide the remaining values by $i$.
The linear forms so obtained agree modulo each pair whose
join misses $i$. A single linear form matches the values at
$a,b,c$, so we may set these to zero too. A point with
nonzero value must now be a diagonal $a+b,a+c,b+c$.
For instance a nonzero value at $b+c$ is proportional to
$b$ modulo $b+c$ and forces all zero points onto the
two lines $ia,bc$. Thus there are at least two nonzero
diagonals. Their two pairs of lines meet only at the four
original vertices. At the three diagonals the values
$t_1 b,t_2 a,t_3 a$, in the order $b+c,a+c,a+b$, would
force $t_1=t_2=t_3=-t_1$ by comparison in pairs.
Hence exactly two diagonals occur. The resulting four
lines of three points cover each point twice. Each misses
at least $D$, requiring length at least $2D$.

For the third assertion a parallel contraction leaves rank
three with vanishing $H^0_3$, so we may again simplify.
No point has weight above $D-1$ by the pencil bound.
Thus there is no coloop. In \eqref{resmap} we have
$H^1(N_3)=0$. A nonzero target would require a triangle,
leaving rank two with $H^0_2\ne0$ on at most $2D-1$
labels, impossible.

For the last assertion a parallel contraction has
$H^1_3=0$ by the preceding assertion. Again simplify
while keeping weights. Each point has weight below $D$
by the pencil bound and strict increase. For any pivot,
$H^2(N_3)=0$ by the rank-three degree-zero test.
A nonzero target in \eqref{resmap} requires a triangle
leaving $H^1_2\ne0$, or a four-circuit leaving
$H^0_2\ne0$. Both require at least $2D$ remaining
labels. This is impossible in the first case. In the
second case every pivot must lie on a triangle absorbing
exactly three labels. This proves the assertion.
\end{proof}

We need the following finite conclusion in rank four, proved in
Section~\ref{quadcheck}. For the set of points with weights $w_i$
write
\[
 B=\sum_i\binom{w_i}2,\qquad
 J=\sum_{\{i,j,k\}\ {\rm collinear}}
         \min\{w_i w_j,w_i w_k,w_j w_k\}.
\]
The triples in the sum consist of distinct points.

\begin{lemma}\label{four}
Suppose a spanning list in rank four has length at most sixteen,
minimum weight at least eight and minimum pencil support at least
eleven. If $H^2_2\ne0$, then the length is sixteen and
\[
                   B<6\qquad\text{or}\qquad 2B+3J<48 .
\]
\end{lemma}

\begin{theorem}\label{six}
In rank six, length at most nineteen, minimum weight at least
eight and minimum pencil support at least eleven imply
$H^3_3=0$.
\end{theorem}
\begin{proof}
Suppose a class $\alpha$ is nonzero. Parallel simplification
preserves it by the rank-five part of Lemma~\ref{aux}. Indeed
the corresponding contraction has length at most seventeen.
Keep all original multiplicities as weights. There is no coloop,
since a point has weight at most $19-d_5\le5$.
For any pivot, $H^3(N_3)=0$. A support of size two leaves
rank four and length at most sixteen, where $H^1_3=0$.
A support of size three leaves rank three with $H^0_3=0$.
Now \eqref{resmap} is injective. In its target, supports of
size three or four leave at most fifteen labels, too few for
$H^1_2$ or $H^0_2$, respectively. Thus some support of size
two gives a nonzero component in $H^2_2$.

Call a line selected if such a component is nonzero for some
pivot on the line. By Lemma~\ref{four} every selected line
contains exactly three labels, and the total length is
nineteen. As every point is a possible pivot, all nineteen
points have weight one. We claim that each point lies on
at least three selected lines.

Fix a pivot $i$. If at most two of its components are nonzero,
delete one of the other points from each corresponding triangle.
The class stays nonzero. For the first deletion this follows
from $H^2_3=0$ on the contraction, in rank five with eighteen
labels and minimum weight at least eight. For the second deletion,
the contraction has length at most seventeen with minimum weight
at least seven and pencil support at least ten. It contains a
parallel pair, since $i$ and the remaining partner on the second
line project to the same point. Use the last assertion of
Lemma~\ref{aux}. In both cases the remaining labels span by
the minimum weight bound.

After $b=1,2$ deletions the map \eqref{resmap} for $i$ is still
injective. Indeed the evaluation minimum is at least $D=8-b$,
the pencil bound at least $D+3$ and each point still has weight
one. For $H^3(N_3)$ a support of size two leaves at most $16-b$
labels in rank four, with $16-b\le 2D+2$. A support of size
three leaves at most $15-b<3D$ in rank three. Lemma~\ref{aux}
gives the vanishing in both cases. But the image of the
restricted class is zero by naturality, since all its nonzero
components lost a member of their support. This proves the claim.

Fix a selected line and project away from it. We have sixteen
remaining labels in the situation of Lemma~\ref{four}. At
least six other selected lines meet the fixed one at a labelled
point. In fact, any other selected line meeting it has its
two or three outside labels in one projected direction.
If the meeting point is unlabelled, there are three outside
labels, and the three pairs among them are available.
Each pair determines at most one line. Thus $B\ge6$, and
the total incidences of the sixteen outside labels with
the meeting lines are at most $2B$.
A skew selected line gives three distinct collinear points
in the projection. For any such triple the number of possible
lines is bounded by each product of two multiplicities, since
two lifts determine the line and it contains just three labels.
Hence the skew lines give at most $3J$ further incidences.
The sixteen outside points each need at least three incidences,
contradicting Lemma~\ref{four}.
\end{proof}

\section{Detecting a quadratic on a plane}\label{quadcheck}

We prove Lemma~\ref{four}. Parallel copies may first be
removed and recorded as weights, since contraction from
a repeated point leaves at most fourteen labels in rank
three, where $H^1_2=0$ by Lemma~\ref{aux}.
Take a cocycle $c$ representing a nonzero class.
It assigns to each ordered pair $i,j$ a binary quadratic
$c_{ij}$ modulo $i,j$, with $c_{ji}=-c_{ij}$.
On independent triples
\[
                  c_{ij}+c_{jk}+c_{ki}=0
                  \pmod{\spn{i,j,k}},
\]
where reduction means mapping to the symmetric power of
the quotient. In fact this equation holds on collinear
triples as well. For such a triple on $T$ the left side
is a quadratic modulo $T$. Its image vanishes modulo each
additional point off $T$, by adding the three cocycle equations
with that point. At least three distinct directions occur
modulo $T$. Otherwise two planes through $T$ contain
everything. Each plane misses weight at least eight, and
there is also positive weight on $T$. A binary quadratic
divisible by three distinct linear factors is zero.

\begin{lemma}\label{frame}
There are four points in a plane, no three collinear, and
a point off that plane on whose combined five labels the
class restricts nontrivially. The same holds on replacing
the fifth point by any point off the plane.
\end{lemma}
\begin{proof}
Fix a labelled basis $D$. By the basis calculation in
Lemma~\ref{rank}, we may first set $c$ to zero on its pairs by
subtracting a coboundary. For any additional point $v$
choose a basis label $i$ in its support. The other three
basis labels project to a basis modulo $v$. The cocycle
equations with $v$ and two of those labels allow us to set
all three values $c_{jv}$ to zero for $j\in D-i$, using
a coboundary supported at $v$. This is the same basis
calculation in degree one. Thus $c_{iv}$ must be divisible
by each nonzero image of the remaining basis labels
modulo $i,v$.

If $v$ has four nonzero coordinates, these give three
distinct directions, forcing zero. If it has two, the
collinear triple equation forces zero. If it has three,
there are two distinct directions and $c_{iv}$ is a
multiple of their product. A nonzero multiple gives
the desired restriction, using $v$ and its three
support labels as the four points. Indeed if the class on
these five labels were zero, its primitive on the basis
would come from a global quadratic. After subtracting the
global restrictions from the primitive we would have
only a quadratic at $v$, vanishing modulo each of the
three other independent directions in $L/\spn v$.
This is impossible for a nonzero quadratic.
We justify replacement of the fifth point below.

Suppose for now that no five-label restriction of the
specified kind is nonzero. Then in this normalization
only pairs $u,v$ outside the basis can have nonzero values.
Take such a pair with $c_{uv}\ne0$. The restriction together
with $D$ is nontrivial, since any primitive after subtraction
of the global restrictions would vanish at each of $u,v$
by the basis argument. No basis point lies in $\spn{u,v}$
by the collinear triple equation. The four basis images
modulo $u,v$ occupy exactly two directions, by divisibility
and spanning.

If these six points contain a triangle, consider the
other three points. If independent, adjoin a triangle
member to make a basis. Normalizing afresh on these six
points leaves only the edge between the other two
triangle members, zero by the collinear triple equation.
Thus in the triangle case the six points must form two
triangles on complementary lines. If there is no triangle,
take two basis points with proportional images modulo
$u,v$. Together with $u,v$ they are a quadrangle in a
plane. Adjoin a basis point whose image is in the other
direction. The restriction has a single nonzero edge
$u,v$ and cannot be a coboundary. Indeed the four points
other than $u$ form a basis, and the three points other
than $u,v$ give three independent directions modulo $u$.
This is a contradiction.

In the case of two complementary lines, some label is off
both lines, since each has weight at most five by the
pencil bound and the other line misses weight at least
eight. Adjoin that label to the six and choose a basis
of the seven containing it. The restriction is nontrivial,
so the preceding argument gives six of these seven forming
two triangles and containing the new label. But a triangle
containing the new label would have to use a point from
each of the original lines, leaving at most two points
on each for the other triangle. This proves existence.

For replacement, let $Q$ be the four points with span
$H$. Fix a splitting $L=H\oplus\spn{P}$ using the first
outside point. On pairs from $Q$, take the coefficient
of $P$ in $c$, a linear form modulo the pair in $H$.
Since $H$ has dimension three this is a degree-two
cocycle for $C_{1,0}(Q;H)$. Its class is independent of
the chosen representative, since coefficient extraction
commutes with restriction among these faces. In the above
normalization, using three points of $Q$ and $P$ as basis,
this class is nonzero. In fact only one edge has a nonzero
value, and a linear primitive after normalization on the
three basis points would vanish modulo two distinct
directions, impossible. Thus the restriction to $Q$ alone
is nontrivial and so is the restriction to any larger set.
\end{proof}

\subsection{The finite test}
Normalize the four points to
\[
       Q=\{e_1,e_2,e_3,e_1+e_2+e_3\}\subset H.
\]
Take one point outside as $e_4$ and normalize all outside
points to fourth coordinate one. The first four basis
labels are $e_1,e_2,e_3,e_4$. Use the normalization in
Lemma~\ref{frame}, always choosing the first basis label in
the support. For $e_1+e_2+e_3$ the remaining scalar may be
set to one by rescaling the cocycle, by the lemma.
The other unknowns are one scalar for each further point
of support three and three coefficients of a binary quadratic
for each pair of nonbasis points. There is a linear equation
for each independent triple with at least two nonbasis
points. Evaluate its three quadratics with alternating signs
at a nonzero functional vanishing on the triple. The
quotient has dimension one, so this tests exactly the
required restriction. Imposing only these equations after
normalization gives a necessary test preserved on passing
to subsets containing the initial five points.

Every list of length below fifteen may be padded to
length fifteen by repeating a label without changing
the configuration of points or decreasing either distance.
At length $m=15,16$ the upper limits on the weight of a
plane, line and point are respectively $m-8,m-11,m-12$.
Outside $H$ there is weight at least eight, spanning rank
at least three. If the rank is three, the length must be
sixteen. Then all points are on exactly one of $H$ and the
outside plane, since each has weight at most eight.

The program \texttt{planes.cpp} enumerates bases of this
outside set in the affine space of triples. At rank three
these are noncollinear triples, at rank four affinely
independent quadruples. Translate one member to the
origin. In rank three discard planes containing a point
of $Q$. Sort the remaining entries and identify frames under
change of origin to another member, common nonzero scaling,
and the following symmetries of $Q$. Permute the entries
of $(x,y,z,0)$, then subtract the last entry from the
first three. These are invertible linear transformations
on the quotient of four-space by the constant vectors.
The four coordinate images there are the four projective
points of $Q$. It suffices to examine one frame per orbit.

For rank four choose an outside basis of minimum score.
For each pair of its points count the sides of $Q$ on
which the difference direction lies. Score the pair ten
if the count is three, one if it is two, and zero otherwise.
Sum over the six pairs. This score is invariant under
the stated symmetries. During extension we reject a new
point if a lower score is obtained with any three old ones.

Start with one label at each point of $Q$ and at each
point of the chosen frame. Run the following search.
\begin{enumerate}
\item Allow increments of the point weights subject to the
three upper limits. At a new point check the frame condition
and test consistency of the linear equations by elimination
modulo five. All failed tests persist on enlargement.
For the rank-three case use only points on exactly one
of the two planes.
\item At sixteen we need only consider $B\ge6$. An increment
at current weight $u$ adds $u$ to $B$. For each possible
point list all increments through its present capacity
from the three upper limits. Take as many of the largest
increments as there are labels to add, disregarding order.
If these are too few or cannot reach six pairs, discard
the branch.
\item If a plane has fewer than eight labels outside, some
addition must be outside that plane. Branch on the first
possible such addition in the fixed point order. Keep it
available for repetition, eliminating earlier choices
outside this plane. If no plane is deficient, branch in
the same way on all additions. This enumerates every
possible final multiset, since the members may be added in
any order.
\item At the target length test $B$ and $J$ directly.
\end{enumerate}

\begin{center}
\begin{tabular}{rrrrrr}
\toprule
$m$ & Outside rank & Frames & Orbits & Consistent & Leaves\\
\midrule
15&4&248000&717&51&0\\
16&3&3120&20&6&5\\
16&4&248000&717&51&9\\
\bottomrule
\end{tabular}
\end{center}
Here frames have a member at zero and the other members
unordered. The consistency column counts orbits passing
the initial linear equations. Leaves are final search
visits, possibly with repetitions under changes of
frame. The fourteen visits at length sixteen all have
$B\ge6$ and $2B+3J<48$. This proves Lemma~\ref{four}.

\section{Three surplus labels in rank ten}\label{rankten}

Assume $M\in\mathcal C_3(10)$. Thus we have twenty-three
labels spanning rank ten, with nonnegative slack on every
proper subspace.

\begin{lemma}\label{initial}
The girth is at least five. Every proper subspace of rank
at least two has slack at least two, and through ranks three
to five it has slack at least three. Also $d_1\ge8$ and
$d_2\ge11$.
\end{lemma}
\begin{proof}
We use the rank-nine argument of \cite[Section~2]{Res}
with the following details on the ranks and bounds.
Every deletion has a witness by the surplus test, so the list
is simple. The proofs of \cite[Lemmas~9.2 and~9.3]{Small}
give strict slack, exclude slack one in codimension two,
and give girth five or more and distance seven or more.
All recognition steps in that proof are in ranks at most
ten and the short-circuit contractions now give rank nine,
excluded by \cite[Theorem~2.1]{Res}.

Six labels in rank four are impossible as in
\cite[Lemma~9.4]{Small}. They would be alone in their
span by girth and the bound of six for plane arcs.
Contract to two axes by complementary triples. The quotient
has rank eight and total surplus three. For a proper
preimage $F$ the new surplus is $4-\delta(F)-2j$,
where $j$ counts triples in $F$. To reach two we need
$j=0$ and $\delta(F)\le2$. Adjoining the six forces the
whole space by strict slack, hence $c=\operatorname{codim}F\le2$.
Surplus three or more would give a $c$-dimensional subcode
on at most $2c+4$ positions, impossible by the Griesmer
bound. Apply recognition and the exclusion in rank eight.

For slack one in a space $S$ of rank five or six put
$k=10-\dim S$. The $2k+4$ outside labels span rank
$k+u$, $u\ge2$, and have at most $2u-4$ coloops.
Indeed removing all coloops gives this bound from the
proper surplus condition, also if the original outside
span was full. In the $u$-dimensional intersection with
$S$ choose two nonzero vectors such that, after any one
outside deletion, the remaining span contains at least
one. Split the coloops into two sets of at most $u-1$
and impose the corresponding hyperplane conditions
separately. Include these two vectors when solving locally.
The maximum surplus is at most one, by girth and strict
slack. The kernel contraction in $S$ with one merged label
gives rank $k+1$ and total surplus three. For proper $F$
containing $S$ the surplus is $-\delta(F)$.
For $F$ missing part of $S$ with $F+S$ proper, it is at
most $1-\delta(F+S)$. Otherwise $F$ is a hyperplane
missing at least two outside labels by construction.
The new surplus is at most two, with equality only in
dimension $k$. Apply recognition in ranks five and six.

For slack one in rank seven the ten outside labels project
to rank three. Each line there has at most three labels
by distance seven, so their directions are distinct.
The argument of \cite[Lemma~2.2]{Res} for the analogous
rank-six space applies. For a local witness the affine
problem on the ten projections must block. Homogenization
with a label $z$ gives the exceptional model of
\cite[Section~8]{Small}, with $z$ special. In fact a
plane through $z$ has at most four labels. Seven to ten
points on a plane missing $z$ with at most three per
line do not block there by the incidence count in
\cite[Lemma~9.5]{Small}, and a witness would extend
past at most four remaining labels. The model therefore
needs at least ten lifted collinear triples out of at
most thirteen possible. Each candidate triple gives
a nonzero lift of its relation into $S$, by girth, and
survives only when the witness kills this lift.

If there are ten or more candidates, choose four lifts
including a proportional pair if possible. Otherwise
choose four spanning at least three dimensions, since a
projective line has just six points. Adjoin them locally
and simplify repetitions. The total surplus is at most
three and proper surplus at most two by the bounds already
proved through rank six. In dimension one there is at most one label
after simplification. In dimension two, surplus two would
need all four new directions, excluded by the choice.
The surplus test or recognition in rank seven supplies a
local witness. This leaves at most nine lifted triples.

This proves slack two. For eight labels in rank five,
now closed, use the two groups of four from
\cite[Lemma~9.5]{Small}. The choice of partition there
uses only distance seven, the Griesmer bound and the
eight-point plane calculation. It ensures no nonzero
evaluation supported on the eight annihilates the kernel.
The resulting list has rank seven and total surplus
three. New proper surplus at least two requires neither
group inside and codimension one or two, as in that lemma.
At surplus three or more we would have a weight at most
six in codimension two or an excluded evaluation on the
eight in codimension one. Thus recognition applies.
The weight-seven argument of \cite[Lemma~9.6]{Small}
also gives rank seven, now on the inactive hyperplane
after contracting the differences of a triple and adjoining
one coefficient label. As there, proper surplus is at most
two, with equality in dimensions one or two excluded by
the six-label and eight-label bounds. This gives $d_1\ge8$.

Finally Griesmer gives $d_2\ge10$. At support ten there
are thirteen inactive labels in rank eight. Use
\cite[Section~3.2]{Fibr} for the two possible patterns
$112222$ and $22222$. One pair merged with the coefficient
label adjoined leaves fourteen in rank seven, with
proper surplus at most one. Two pairs without that
label leave thirteen in rank six, with proper surplus
at most two. Equality in dimension two would put six
inactive labels in rank four. Thus both merger tests
apply by the surplus test. The incidence count on five
differences there needs slack three only through rank
five. If their rank is two and a mark lies on their
line, the active span contains all ten active labels
and this mark, so has rank at least seven by slack two.
This gives the required independence of the five
representatives modulo the differences. Thus the same
argument excludes both patterns.
\end{proof}

\subsection{Small projection ranks}
A blocking list has zero product in the truncated
symmetric algebra $\mathrm{Sym}(V)/(v^5:v\in V)$.
Indeed any surviving term there would survive in top
total degree when reducing the product by $X_i^5=X_i$
in basis coordinates. A nonzero reduced polynomial of
individual degrees below five cannot vanish on the whole
space, by interpolation.
Apply the weighted root lemma and the independent-face
resolution of Wu and Peng \cite[Sections~2 and~3]{WP}
as in \cite[Section~2]{Piv}. For a minimal vanishing
subproduct of size $m_0$, a chosen root gives
\[
 H^q_{m_0-5-5q,q}\ne0
\]
on the simple projection of that subproduct from the root.
The further pivot steps give $0\le h\le q$ and a subspace
$U$ spanned by labels of dimension $a\le1+2q+h$ containing
at least $a+h$ labels. The number of distinct nonzero
directions modulo $U$ is at most $18-5q-h$, since
restoring an omitted label adds at most one. Here $U$
may be the full space. Necessarily $q\le3$.

For $q\le1$ use the proof of \cite[Lemma~3.2]{Proj}. At $a=1,2$
girth forbids a merger. At $a=3$ there is a local basis
and at least seven pairs. At $a=4$ there is a local
five-circuit and at least six pairs. The pair sizes use
slack three only through rank five. The cited proof
chooses a local witness merging two pairs. Contract
its kernel, merging the local labels to one and performing
the two mergers. The result has rank eight or seven
and surplus three. In a proper preimage $F$ containing
$U$ the surplus is at most $2(a-1)-(|M(U)|-1)-\delta(F)$.
If $F$ misses part of $U$ but $F+U$ is proper, the bound
is $2a-|M(U)|-\delta(F+U)$. Both are at most one. In
the last case $F$ is a hyperplane, so the new surplus
is at most $2a+3-d_1$. Equality at three requires
$a=4$, exactly eight missing labels, and neither of
the chosen pairs contained in $F$. This misses the five
local labels and both full pairs, impossible. Hence
recognition applies and excludes $q\le1$.

For $q=2$ set $k=10-a$ and write $k+c$ for the actual
number of directions. Their weights total at most
$13+k-h$. We have $k\ge5-h\ge3$ and $c\le3$. The
lightest $c+2$ groups have total weight at least eleven
by killing the other $k-2$ directions. Their largest
weight is at least three, so
\[
         11+3(k-2)\le13+k-h,\qquad 2k\le8-h.
\]
This forces $h=2$, $k=3$ and total weight fourteen.
There are nine labels in $U$. No group has weight
above three. Four or fewer groups are impossible,
so the decreasing multiplicities are among
\[
                33332,\quad333311,\quad333221,\quad332222.
\]

\subsection{Fourteen outside labels}\label{fourteen}
Normalize each group to a common projection $Y_i$ and
write its labels as $Y_i+x_{ij}$ using a splitting
with $x_{ij}\in U$. Let $p_i$ denote its size. Every
line of projected points has weight at most six by
$d_1\ge8$. For $s,t$ with $p_s,p_t\ge2$ write
\[
 c_{st}=[X_1^4 X_2^4 X_3^4]\,
       \frac{\prod_i Y_i^{p_i}}{Y_s Y_t},
\]
using the three quotient variables. These coefficients
are computed in \texttt{fourteen.py}. Normalize the
three heaviest directions to the basis, permissible
by the line bound. Complete by ordered distinct points
among the remaining twenty-eight of $\PG(2,5)$.
Reject any line weight above six. Sum the polynomial
over projective points to test nonvanishing. The full
affine sum is four times this sum by degree twelve,
and equals minus the coefficient by the power sums.
\begin{center}
\begin{tabular}{lrrr}
\toprule
Weights & Retained & $c_{ss}\ne0$ for some triple &
 Remaining\\
\midrule
$33332$ & 96 & 96 & 0\\
$333311$ & 480 & 480 & 0\\
$333221$ & 1344 & 1344 & 0\\
$332222$ & 480 & 384 & 96\\
\bottomrule
\end{tabular}
\end{center}
In each remaining case all six $c_{st}$ for distinct
doubles are nonzero and all coefficients for one double
and one triple are zero.

For a triple with $c_{ss}\ne0$, contract the two
differences of its three labels in $U$. Their span contains
no local label by girth. For any such contraction by two
dimensions, proper and total surplus in the local quotient
are at most two by slack two. Equality in dimension two would
put six labels in dimension four. Thus after simplifying
parallel groups we have a local witness. All three intercepts in the
triple agree, so we need just twelve affine exclusions on
the three quotient variables. The sum of their product is
nonzero by the coefficient. This gives a witness upstairs.

For the remaining cases write $d_s$ for the difference
and $m_s$ for the mean of the two $x_{sj}$ in each
double. If any two differences span no local label, the
same argument works using $c_{st}$. The differences are
nonzero and projectively distinct by girth. Put $R$ equal
to the dimension of their span. We need to control the
rank of the lifts of the four projected directions.

Contract just $d_s$ and merge the corresponding double.
The product on the quotient variables now has thirteen
factors. Its sum over the three variables is minus the
evaluation of the linear expression
\[
              c_{ss}m_s+2\sum_{t\ne s} c_{st} m_t
\]
where the sum runs over the other doubles. Indeed the sum
picks exactly total degree twelve, and the coefficients
from removal in a triple vanish by the mixed test. The expression
is in $U$. In terms of full lifted means the projected
part vanishes by translation invariance of the sum.
Indeed adding the values of a linear functional on the
projected directions to the intercepts simply translates
the summation variables.
If this expression were nonzero modulo $d_s$, add its
image to the projected local list. Its maximum surplus
is at most one, since every positive-dimensional preimage
has slack at least two. A witness there would make the
sum nonzero. Thus the indicated combination of full
lifted means belongs to $\spn{d_s}$. Since the mixed
double coefficients are nonzero, the eight labels of the
doubles span at most $3+R$ dimensions.

Suppose every join of two differences contains a local
label. If $R=2$, the eight labels would then have rank at
most five, impossible. If $R=3$, the three joins of a
basis carry three distinct local labels, since the
differences themselves are unlabelled. Together with the
eight labels they give eleven in rank at most six, violating
slack two. For $R=4$ the six joins between basis members
need six local labels in rank four, again impossible.
This excludes $q=2$.

\begin{proof}[Proof of the rank-ten assertion]
Only $q=3$ remains. Thus $20\le m_0\le23$. At most three
labels are omitted, so the subproduct still spans by
$d_1\ge8$. By girth the projection from the root spans
rank nine without any parallel copies. Lemma~\ref{rank} gives
\[
                     9\le 3+(m_0-20)+3,
\]
so $m_0=23$. Now $H^3_{3,3}\ne0$ on the projection.
Apply Theorem~\ref{exterior} three times, retaining
parallel copies. The resulting spanning list has rank
six, at most nineteen labels, minimum weight at least
eight and minimum pencil support at least eleven.
This contradicts Theorem~\ref{six}.
\end{proof}

\section{Support bounds in rank fifteen}\label{supports15}
Through Section~\ref{last15} suppose $M\in\mathcal C_2(15)$,
in a space $V$ of dimension fifteen. We will need several
uses of the rank-ten result. First, we record the following
consequence of its proof.

\begin{lemma}\label{eleven}
In rank eleven a blocking list of twenty-five labels with
proper surplus at most two, attaining two only above
dimension two, belongs to $\mathcal C_3(11)$. Its minimum
evaluation weight is at least eight.
\end{lemma}
\begin{proof}
The proof of \cite[Lemma~9.1]{Small} applies in rank
eleven using the surplus test through that rank. The initial
steps of Lemma~\ref{initial} through the weight-seven
exclusion work with the rank increased by one.
More explicitly, the strict slack and girth arguments
of \cite[Lemmas~9.2 and~9.3]{Small} now use short-circuit
contractions in rank ten. The six-label exclusion
gives rank nine. The slack-one spaces in ranks five
through seven have codimensions six through four, so
the single-axis contractions have ranks seven through
five. The slack-one space in rank eight has ten outside
labels with the same homogenization in rank four.
The four additional lifts can be adjoined locally in rank
eight by the same lower-dimensional slack bounds and
recognition. Finally the contraction of eight in rank
five and the weight-seven construction both give rank
eight. These all fall within the available exclusions.
\end{proof}

\begin{proposition}\label{slack15}
The list $M$ has girth at least five, $d_1\ge8$, $d_2\ge12$
and slack at least three in proper dimensions at least
three. The slack is at least four in dimensions seven and ten.
\end{proposition}
\begin{proof}
As for \cite[Section~3]{Res}, every deletion is
solvable by $\E(19)$. Apply \cite[Section~5]{Small}
through the weight-seven construction with the new rank
fifteen. The initial tests have two-surplus rank at most
fourteen. The contractions for six labels of rank four,
eight of rank five and weight seven have ranks thirteen,
twelve and twelve respectively. Thus the girth and first
weight have the stated bounds. Proper slack is at least
two in dimensions at least two, and at least three
in dimensions three through five.

For slack two at rank $r\ge6$, the codimension $k$ lies
between four and nine by the Griesmer bound on $2k+4$
positions. As in \cite[Lemma~3.2]{Res}, solve locally
with the two extra vectors used in Lemma~\ref{initial}.
The single-axis contraction gives rank $k+1$ and surplus
three, with proper surplus at most two and equality only
in dimension $k$. The upper endpoint ten now follows
from Section~\ref{rankten}.

For eleven labels in rank seven use the same partition
and count of local evaluations as in
\cite[Lemma~3.2]{Res}. The two supports have sizes
$g$ and $11-g$, $2\le g\le4$. The larger evaluation can
be chosen with no extension vanishing on all but at most
one outside label. Here are the changed counts.
The twenty-one outside labels span rank $8+u$ and have
at most $2u-8\le6$ coloops by proper slack three after
deleting all coloops if any. For $11-g=7,8,9$ the
lower bounds for local choices before scaling are
$10,25,100$ as there. The upper bounds for bad choices
after scaling are $1,6,21$. Indeed we still have
$d_2\ge10$ by Griesmer. Two bad choices at size seven
would give a pencil on at most nine positions.
At eight, a word using no outside position excludes
any other bad choice by the same argument. Otherwise
there is at most one choice per coloop. At nine, if
there is a word using no outside position, then $u<7$
and there are at most four coloops, with at most five
choices per coloop in addition to the one such word.
Without such a word there is again at most one per coloop.
Since each projective choice gives four evaluations,
the local count suffices.

We spell out the general contraction used here and below.
Suppose $S$ has rank $r=6,7,8,9$, slack three, and
two local evaluations with nonempty complementary supports
of sizes $g,2r-3-g$, $g\le5$. Suppose the second one has
no extension vanishing on all but at most one outside label.
Contract their common kernel in $S$ and identify the labels
on each support to one axis. This gives rank $k+2$ and
surplus three, where $k=15-r$. For a proper preimage
$F$ let $z=\dim(F\cap S)-(r-2)$ and $j\le z$ count axes
in its image. If its new surplus is $v\ge2$, counting
the added labels gives
\[
       \delta(F+S)\le3-v+j-2z.
\]
Thus $F+S=V$, $z\le1$, and at most $5-v+j-2z$ outside
labels are missing from $F$. At $v\ge3$, if $z=0$ the
first evaluation extends by zero on $F$ with weight at
most seven. For $z=1$ and $j=1$ the missing axis
evaluation extends with at most one further position,
impossible by distance or construction. If $z=1$ and
$j=0$ we have $v=3$ and all $2k+5$ outside labels are
in the image of $F$, of dimension $k+1$. A proper
subspace of that image attaining surplus two or more
must have $z=0$ and hence has surplus two in dimension
$k$. Thus the image has a witness by recognition and
the exclusions through rank ten. It extends past the two
remaining labels by a shift.

Otherwise recognition applies in rank $k+2$. This excludes
$r=7,8,9$. At $r=6$, Lemma~\ref{eleven} requires minimum
weight at least eight in the contracted list. In particular
this case too is impossible if the first evaluation extends
with at most six further positions, since it descends to
weight at most seven. This completes the rank-seven
exclusion and records the other cases for later use.

For the pencil bound apply \cite[Section~3]{Fibr}
as in \cite[Lemma~3.2]{Res}. The common kernel has
dimension thirteen. For support ten, one pair with
the coefficient label gives twenty-three labels in rank
twelve, and two pairs without it give twenty-two in
rank eleven. For eleven, two pairs or a full triple with
the coefficient label give twenty-two in rank eleven.
A full triple with a further pair without that label
gives twenty-one in rank ten or eleven. The proper
surplus tests use the same bounds. In particular a
two-dimensional space attaining surplus two after the
triple and pair in rank ten would put eleven labels in
rank seven. For the two-pair test with the extra label
the possible exceptional plane is as in
\cite[Lemma~3.1]{Fibr}. The remaining incidence arguments
need only girth, slack three and the rank-seven exclusion.

Finally seventeen labels in rank ten would give a
five-dimensional evaluation subcode on at most fifteen
positions. It uses exactly fifteen since $d_2\ge12$.
Every four columns of a generator matrix must be
independent. Otherwise killing them leaves a pencil
on at most eleven positions. This contradicts the
thirteen-column bound in \cite[Lemma~7.1]{Coll},
from \cite{Bou}.
\end{proof}

\section{Splitting a weight-eight word}\label{mergers}
We now prove a restriction on projections of $M$ which
does not require a choice of pivots.

\begin{proposition}\label{eightword}
Suppose a weight-eight evaluation has its active labels
in two groups $A,B$ projecting onto two distinct points
modulo a subspace $U$ of the inactive hyperplane $H$.
Normalize the active labels to value one. Suppose either
of the following holds.
\begin{enumerate}
\item The quotient by $U$ has rank two and the remaining
nonzero images form just one more group, of size at most six.
\item The quotient has rank three, and all nonzero images
form a circuit of four directions with the two inactive
groups of sizes four and at most five.
\end{enumerate}
Then $M$ has a witness.
\end{proposition}

\begin{proof}
We use the following two choices of mergers, all within groups.
A mark is a label in $H$. If there are four active labels
in one group whose three differences from the first span no
mark, choose these four and merge them all. Such four exist
in any group of size at least five. Indeed take five labels.
If their rank is four their span contains no further label
by the slack bound. Otherwise they are independent. Each of
the five quadruples gives a three-space of differences. Two
such spaces meet in the differences of the three shared
labels, containing no mark by girth. But their common
ambient five-space contains at most seven labels.
The same merger can be used in a group of size four
if its difference space contains no mark.

Thus we are left with two groups of size four, each
having a mark in its three-space of differences.
Call these spaces $X,Y$ and put $R=\dim(X+Y)$.
Their sum together with one representative of each
group has rank $R+2$ by independence modulo $U$.
It contains the eight labels and all marks of $X+Y$.
Consequently $R\ge4$ and the number of marks is at most
$1,2,5$ at $R=4,5,6$, respectively, by
Proposition~\ref{slack15}. Choose a triple of $A$ with
difference plane $L$ in vector dimension two, such that
$Y$ has rank at least two modulo $L$. This is automatic
for $R\ge5$. At $R=4$ take $L\ne X\cap Y$, possible
since the triple differences together span $X$.
For $R\le5$ the pairs in $B$ give at least three distinct
nonzero directions modulo $L$ from an affine triangle.
At most two are spoiled by marks. At $R=6$ the sum
is direct. A mark in either summand spoils no joining
space of $L$ with a pair difference in $Y$, by girth.
Each of the at most three remaining marks can spoil
only one pair, by projection to $Y$. Thus we can merge
a triple in $A$ and a pair in $B$ so that their three
differences span a three-space containing no mark.

Let $K\subseteq U$ be the three-space in either construction.
Choose representatives of the five remaining active positions
and let $h$ be their sum. Its image modulo $K$ does not
depend on these choices. We have $h\in H$ but $h\notin U$
since the two group counts are positive and sum to five.
In $H/K$ use the twenty-four inactive labels together
with $h$. A witness on this list would lift to an
evaluation for which the five active values have nonzero
sum. They cannot exhaust the field, so a shift by the
original weight-eight word finishes the proof.

The new list has rank at most eleven and total surplus
three in the ambient space. If it belongs to
$\mathcal C_3(11)$ we contradict Lemma~\ref{eleven}.
In the first case of the proposition a functional killing
$U/K$ has weight at most seven. In the second case the
two inactive groups project to independent directions
in $H/U$. Kill one of them to get weight at most six.

For a proper nonzero subspace with preimage $F$ in $H$,
its surplus before any simplification is
\[
                 6-\delta(F)+\mathbf 1_{h\in F}.
\]
For the four-label merger $\delta(F)\ge5$, by adjoining
one of the four and gaining at least four labels.
For the triple and pair $\delta(F)\ge4$, by adjoining
one member of each and gaining at least five labels.
In the latter case if the sum is the full space, then
$F$ has codimension two in $V$ and $\delta(F)\ge6$
by $d_2\ge12$. If the image of $F$ has dimension two,
in the latter construction we even have $\delta(F)\ge5$,
by slack four in rank seven.

If six distinct directions occur in a two-dimensional
space we deal with them below. Otherwise simplify
proportional labels. If the maximum surplus is at most
two, the surplus test gives a witness. If it is three
choose a subspace of smallest dimension $j$ attaining
three. Any witness there extends by affine avoidance,
by maximality of surplus. If $j\ge5$ use recognition,
including Lemma~\ref{eleven} at eleven. The full rank
case at eleven requires that no simplification occurred,
and was just excluded.

\subsection*{Three or four dimensions}
It remains here to consider $j=3,4$. The attaining space
must come from the triple and pair, with $h$ present.
Its preimage $F$ has rank $j+3$ and contains $2j+2$
inactive labels. Adjoin one representative of each
merged group. The resulting space $S$ has rank $j+5$
and exactly $2j+7$ labels by slack three. The five
active labels in it support the restriction of the
weight-eight word. To obtain a complementary evaluation,
annihilate all five. On the quotient of $S$ by their span
we have the $2j+2$ inactive labels in $F/K$, since their
five active companions span dimension five and meet $F$
in $K$. This list on $F/K$ has a witness, by minimality
of $j$ and the surplus test.

Suppose the list on $F/K$ with $h$ included blocks.
All complementary choices then kill $h$. In $j$ variables
the product of the $2j+2$ labels is a nonzero function.
The reduced leading monomial bound used in
Proposition~\ref{slack15} gives at least five choices
for $j=3$ and fifteen for $j=4$. Thus there are at least
two and four projective choices, respectively. At $j=3$
at most one can extend using at most one further
position outside $S$, since two global words would give
a pencil on at most ten positions. At $j=4$ at most
three can extend in this way. Indeed any two bad choices
must use distinct single outside positions, since otherwise
their union would have size at most eleven. Four choices
killing $h$ would be dependent in their local space.
The same relation on their global extensions gives a
nonzero word on at most four positions, impossible.
We can therefore apply the two-axis argument in
Proposition~\ref{slack15}, with $g=5$ and $r=j+5$.
This excludes the obstruction.

\subsection*{Six directions in dimension two}
Let $F$ be the preimage of such a two-space. The bounds
above force $\dim F=5$, with five inactive labels in $F$
and $h$ furnishing the sixth direction modulo $K$.
In particular $K+\spn h$ contains no inactive label.
After a four-label merger adjoin one of the four labels
to $F$. The resulting six-space has exactly nine labels
by slack three. Again the weight-eight word supplies the
small support. A complementary evaluation on the other
five exists since they project to five directions in
dimension two after killing the four. It cannot extend
to weight at most six. The original word uses just
four labels outside the six-space. Thus the rank-six
case of the two-axis argument in
Proposition~\ref{slack15} excludes this possibility.

For the triple and pair write $A=(a_1,a_2,a_3,a_4)$
and $B=(b_1,b_2,b_3,b_4)$, with the initial three
and two positions merged respectively. We have
\[
      h=a_1+a_4+b_1+b_3+b_4\pmod K.
\]
For at least one of $v=b_3-b_1,b_4-b_1$ we claim
that $K+\spn{h,v}$ contains no inactive label.
Neither $v$ lies in $F$, since adjoining $a_1,b_1$
to $F$ would then put eleven labels in rank seven.
If the claim fails for both, adjoin both differences to $F$,
increasing its dimension by $t=1$ or $2$. The enlarged
space $F'$ contains at least $5+t$ inactive labels,
since for each independent increment there is a label
on the corresponding direction modulo $F$.
Now $F'+\spn{a_1,b_1}$ contains all eight active labels
by the expression for $h$. At $t=1$ this puts fourteen
labels in rank at most eight. At $t=2$ it puts fifteen
in rank at most nine. Thus $t=2$, rank nine and equality
are necessary. But the mark in the difference space
of $A$ must then lie in $F'$, since no new inactive label
is available. It is outside the triple differences by girth.
So $a_4-a_1$ lies in $F'$ as well. The expression for $h$
now gives $2a_1+3b_1\in F'$, contradicting rank nine.

Contract $K'=K+\spn{h,v}$ for a successful choice of $v$.
It has dimension five. It suffices to solve on the inactive
labels of $H/K'$ since the two triples now leave just four
active values. The five inactive labels in $F$ become
one, so there are twenty labels in dimension nine.
For a proper preimage $D$ in $H$ containing $K'$,
we have $\delta(D)\ge5$ by adjoining the two triples.
In case they yield $V$ use codimension two as before.
If $D$ contains $F$ the new surplus is at most
$10-\delta(D)-4\le1$. Otherwise $D+F$ adds five
labels in one dimension. If $D+F$ is proper in $H$,
then $\delta(D)\ge8$ by the same bound on $D+F$,
giving surplus at most two. Equality in dimension two
would put six inactive labels in $D$ of rank seven.
After adding $F$ and the two triples we would have at
least seventeen labels in rank at most ten, impossible.
Finally if $D+F=H$, then $D$ misses the five labels in
$F$ and has image of dimension eight with at most nineteen
labels. Thus surplus three is possible only in dimension
eight. After simplifying proportional labels use recognition
in that dimension and extend from a maximizer, or use
the surplus test if the maximum is at most two. This
completes the proof of the proposition.
\end{proof}

\section{The last contraction in rank fifteen}\label{last15}

\begin{proposition}\label{profiles15}
For every successful sequence of the pivot argument on
$M$ we have $q=h=4$, $a=13$. The projected directions
form a circuit of size three with one of the following
multiplicity patterns.
\[
                455,\quad177,\quad267,\quad357,\quad
                366,\quad447,\quad456,\quad555 .
\]
The same list of patterns is necessary in any rank-two
projection of total nonzero weight at most fifteen
with at most three directions.
\end{proposition}
\begin{proof}
For $q\le1$ use the proof of \cite[Lemma~3.2]{Proj} again.
Proper slack three and girth give the two mergers there,
and the contractions at $a=3,4$ have rank thirteen and
twelve with maximum surplus two. Indeed proper surplus two
requires the hyperplane case there with $2a+2-8\ge2$,
hence $a=4$ and image dimension eleven. Use the surplus test.

For $q\ge2$ put $k=15-a$ and let $k+c$ be the actual
number of nonzero directions. Write $w$ for their total
multiplicity. From the pivot bounds and Proposition~\ref{slack15},
\[
 k\ge14-2q-h,\quad
 0\le c\le27-5q-h-k\le13-3q,\quad
 w\le17+k-h.
\]
In particular $q\le4$ and $k\ge2$. The $(c+2)$nd
smallest weight $t$ satisfies
\[
           12\le(c+2)t,\qquad 12+(k-2)t\le w .
\]
For $q=2$ we need $t\ge2$, giving $k\le9-h$
against $k\ge10-h$.
For $q=3$ we have $t\ge2$ and $k\ge8-h\ge5$.
Having $t\ge3$ would give $2k\le11-h$, impossible
for $h\le3$. Thus $t=2$, $c=4$, and the six smallest
weights are two. All groups are doubles with at most
one increased to a triple, since $w\le2k+9$.
There are at least nine groups. A four-row parity
check matrix on the directions has every three columns
independent and every five of rank four. Otherwise
we have a word on at most seven original positions
or a pencil on at most eleven. With a triple, identify
two of its members by contracting one difference locally.
No label is killed by girth and the maximum surplus
in this local quotient is at most one by slack two.
Thus we can first choose a local witness.
Each group now allows at least three values in the
affine correction problem. Fix all but nine at permitted
values. The nine-column result of
\cite[proof of Proposition~4.1]{Res} attains every target
on the remaining columns, giving a witness.

At $q=4$ we have $c\le1$, $k\ge6-h$ and $w\le 11+2k$.
Indeed $h\ge6-k$. At $c=0$ we need $w\ge8k$,
impossible for $k\ge2$. At $c=1$ we have $k=6-h$.
Every two weights sum to at least eight by killing the
other $k-1$ directions. Thus $4(k+1)\le w\le11+2k$,
so $k\le3$. At $k=3$ the weights must be
$4444$ or $4445$. At $k=2$ all weights are at most
seven. In both cases the directions form a circuit,
since a missing term of the unique relation would
permit an evaluation on just its group.

In rank three take two groups of four as active, by
killing the other two directions. Proposition~\ref{eightword}
excludes this. In rank two any pair of groups summing
to eight can likewise be active. Unless the remaining
group has size seven the same proposition applies.
Sorting three positive integers of sum at most fifteen
now gives exactly the displayed possibilities. The last
argument for rank two only uses the weight and direction
limits.
\end{proof}

\subsection{Reaching the last step}
By \cite[Section~2]{Piv}, after the root the steps use
a nonzero group $H^e_{d,x}$. At a simple state a pivot
of our choice may be deleted at cost one in $d$,
contracted at cost one in $x$, or contracted with a
minimal support of size $s\ge2$ at cost $s$ in $e$ or
at cost $s-1$ in $e$ and one in $d$. The last choice
is a shift. Parallel copies are simplified for free
or contracted at cost one in $e$.

Here $h=q=4$ forces four triangle shifts, with no
other use of $e$, and $a=13$ forces all four exterior
steps. These steps and the root use seventeen original
labels. At most eighteen end inside by
Proposition~\ref{profiles15}, allowing at most one extra.
For $m_0$ factors in the minimal vanishing subproduct,
the initial polynomial degree is $m_0-25$.
Thus there are $m_0-29$ paid deletions. Each covers
one entire final class and each omitted label supplies
a singleton class. Indeed every final direction has to
use a payment or an omitted label, and together there
are just three of them. Freely simplified parallel
members are followed through the retained representative.
In particular an early payment of a singleton or an
omission forces the pattern $177$, and there can be
only one such event.

At any state with at least two contractions remaining
we can choose a pivot of multiplicity one, recording
multiplicities after each parallel simplification.
Otherwise the at least two distinct points that have to
be absorbed would cost two extra labels. Thus by
choosing singletons until just one contraction remains
we reach one of two situations. Either no payment or
omission has occurred, or just a singleton is absent.
In the latter case the missing class is distinct from
all remaining points in every subsequent successful
projection. Write $b=0,1$ for its absence count. Restore
it for geometric weight counts, using the original
list in the current quotient. A point not present in
the cohomology list contributes no condition there.

\subsection{An exterior step}
If the last contraction is exterior, we are in rank
three on at most sixteen labels, since sixteen labels
were already used. The nonzero group is $H^0_{3-b,1}$.
If needed multiply a representative by the missing label.
This gives a nonzero vector of cubic polynomials $P$ with
\[
       P\bmod u=0\quad\text{in}\quad
       \mathrm{Sym}^3(L/\spn u)\otimes(L/\spn u)
\]
at every point $u$ of the full list, where $L$ is the
current space. Call a point bad if it divides all
polynomial components. Divide out the distinct bad
points, say $l$ of them. The remaining vector has
degree $3-l$. At any good point $u$, reducing just the
polynomial factor of the original vector leaves a
nonzero cubic times $u$. The cubic is divisible by
each different direction modulo $u$ coming from
another point. Indeed reducing the polynomial further
by that second point forces the vector value into
both independent one-spaces. The divided vector gives
the same test among the good points with bound $3-l$.

Write $N$ for the total weight. Each point has weight
at most $N-12\le4$, and each line has weight at most
$N-8$. There is a good point since the list spans
and at most three points are bad. Indeed just three
points would require weight at least eight at each.
Each good center sees at most three directions, so
Proposition~\ref{profiles15} forces weight at least
fourteen away from it. Thus each good point has
weight at most two and $N\ge15$.

If all points are good, no line contains four distinct
points, as viewed from any point off it. There are
therefore at most $1+3\cdot2=7$ points, too few.
If the good points span and $l>0$, each good point
sees at most two directions among the others. A basis
then allows no fourth good point, since an extra point
introduces a third direction from some basis point.
Also $l=1$ in this case, giving weight at most ten.
If the good points have rank one, a good center leaves
weight at most twelve. Finally, if they have rank two
the line bound forces at least two bad points, hence
exactly two by the degree bound. Both have weight four
and $N=16$. On the good line there is weight eight
on at most six points, so some good center has weight
two. It would give $446$ since the three directions
are distinct, again excluded.

\subsection{A triangle step}
If the last contraction is a shift, we have rank four,
length at most eighteen and a nonzero class in
$H^1_{4-b}$ on the present points. First exclude $b=1$.
Then seventeen labels are present, the last triangle
using exactly three and the two remaining directions
seven each. Every present point must lie on a successful
triangle. Indeed payment requires a whole class of
weight seven, whereas a point has weight at most
$18-d_3\le5$. Thus all present points have weight one.
For one such triangle on a line $T$, the two groups of
seven occupy two planes through $T$, off the line.
A successful triangle through an outside point in
the first plane must be in that plane, since a line
not in either plane can have at most two of the points.
The seven in the opposite plane must then project to
one direction. Indeed there are seven other remaining
points from the first plane all on one projected direction,
already a full class. So the seven in the opposite plane
are on one line meeting $T$, impossible.

Suppose then that $b=0$. For a singleton pivot,
the map \eqref{resmap} on $H^1_4$ is injective.
There are no degree-one spanning faces in $N_4$.
If $H^1_3$ survived after the payment, the preceding
argument with $b=1$ would apply. There is a singleton
since a successful triangle can use at most one
additional label. Consequently we have a nonzero
component of the residue map on some triangle
with line $T$. We explain the geometry of this
component.

For a degree-one cocycle set the value at a point
$i$ to zero by a global polynomial and write the
value at each other $j$ as $i f_j$ modulo $j$.
On a triangle $i,j,k$ the residue is, up to sign,
$(f_j-f_k)\bmod T$. It does not depend on the choice
of global lift, since changing it adds the restrictions
of a common polynomial after division. This is the
connecting map of \eqref{resmap} on the pair $j,k$.
A nonzero cubic residue is divisible by every
direction outside $T$ in $L/T$, by comparison with
the value at that outside point. There are at most
three such directions, hence exactly three by
Proposition~\ref{profiles15}, since the line contains
at least three labels. The line therefore has weight
at most four. These conclusions hold for every
triangle with nonzero residue.

Consider one group off $T$ and the vector three-space
$D$ that it spans with $T$. Choose a complement to $D$
and extract the coefficient of degree two in its one
variable on the labels in $D$. This gives a quadratic
degree-one cocycle in $D$, since restrictions there
commute with coefficient extraction.
The triangle on $T$ still has nonzero residue. Indeed
the original cubic is a nonzero scalar times the
product of the three projected directions, exactly one
of them in $D/T$. Its coefficient at the square of
the complementary variable is therefore nonzero.
More generally any triangle having a nonzero residue
in the extracted cocycle also has one in the original.
To see this, use its first point for normalization before
extraction. Division by that point commutes with taking
the coefficient, and a prior change of representative
extracts to a coboundary.

If the group contains at least two points, there is
a quadrangle in $D$. Take two group points and two
points of $T$ different from the intersection of their
join with $T$. Apply the quadrangle calculation of
Lemma~\ref{aux} to the extracted nonzero class.
With just one nonzero diagonal value, all points are
on two lines through that diagonal. Each line contains
the diagonal and two quadrangle vertices. Each of those
triples has nonzero residue, since the value at the
diagonal is a nonzero multiple of the product of the
two line directions modulo that point. Thus both lines
have weight at most four. One of them is $T$, since
$T$ contains at least three points. The group has
weight at most three. With two nonzero diagonal values,
the four lines of three points each have nonzero residue
by the same calculation at the corresponding diagonal.
The only collinear triples are the four indicated ones,
as is seen from $a,b,c,a+b+c$ and two of their three
diagonals. So $T$ is one of them. Each pair of the three
off-line points is on a triple with a point of $T$,
giving pair weight at most three and total group weight
at most four.

A group of weight above four therefore consists of
one point. Each such point has weight at most five
and two of them cannot occur since a line has weight
at most $18-d_2\le6$. The three groups together have
weight at most $5+4+4=13$, contradicting
Proposition~\ref{profiles15}. This proves
$\mathcal C_2(15)=\varnothing$.

\section{One more form in rank twenty}\label{extra20}

Suppose $\E(20)$ fails. A subspace of smallest dimension
attaining surplus one must be the whole space. Otherwise
solve there by $\E(19)$ and extend by affine avoidance
at nonpositive surplus. We have a blocking list $M$
of forty-one labels, nonpositive proper surplus and
rank twenty. In particular every single deletion has a witness.

\begin{lemma}\label{bound20}
The girth is at least five, $d_1\ge8$ and $d_2\ge12$.
Proper slack is at least three in dimensions at least
three and at least four in dimension seven and from
dimension eleven on.
\end{lemma}
\begin{proof}
Use \cite[Section~3]{Piv} as in
\cite[Proposition~4.1]{Res}. The first slack, girth and
distance tests use $\E(19)$ and the matrix theorem.
The contractions of six in rank four and eight in
rank five give ranks eighteen and seventeen with
maximum surplus one. The single-axis contraction at a
remaining space of slack two has rank at most fifteen,
with maximum surplus two and equality only in the
last two dimensions. Indeed the space has dimension
at least six and codimension at least four. We can now
use the surplus test through fifteen by the preceding
section. Weight seven gives rank seventeen with
maximum surplus one. In the two-axis test for eleven
in rank seven, the resulting rank is fifteen with
surplus two, the proper equality cases being in ranks
thirteen and fourteen. For support ten the one-pair
and two-pair tests give thirty-two labels in rank
seventeen and thirty-one in rank sixteen, respectively.
For eleven, the tests give thirty-one in rank sixteen
or thirty in rank fifteen or sixteen.
These have nonpositive total surplus, and the only
proper subspaces to check at surplus two have rank
at most fifteen. The one-pair case at rank seventeen
has nonpositive proper surplus after simplification
in dimension one. The exceptional plane argument in
the two-pair test is unchanged.

For slack three in dimension $r\ge11$ repeat the
single-axis argument in \cite[Section~6]{Res}.
The outside labels number $2k+4$ with $k=20-r$,
so $4\le k\le9$. Choose the two extra vectors locally
as in Lemma~\ref{initial}. The quotient has rank
$k+1$ and surplus three, with proper surplus at most
two and equality possible only in dimension $k$.
Use recognition and Section~\ref{rankten}.
\end{proof}

Write $a=\dim U$ for a successful projection as in
Section~\ref{rankten}, with $k=20-a$ and $k+c$ actual
directions of total weight $w$. We have
\begin{equation}\label{more}
 k\ge19-2q-h,\quad 0\le c\le36-5q-h-k\le17-3q,
 \qquad w\le21+k-h.
\end{equation}
Indeed the final space must be proper since
$5+5q+h\ge2a+3$. In particular $q\le5$ and $k\ge4$.
As in \cite[Section~2]{Inc}, a witness on $U$ can be
extended arbitrarily and corrected by a functional
killing $U$. On normalized group representatives the
possible corrections are the kernel of a full rank
$c$-row parity check matrix. We seek a word in lists
of allowed values, one list per group. Identifying two
labels by killing their difference saves one exclusion.
Any column dependence has weight at least eight and
two independent ones have union of weight at least
twelve. The weights for these tests are the original
multiplicities even when allowed lists have been enlarged
by identifications.

\begin{lemma}\label{sixteen}
A member of $\mathcal C_2(16)$ has girth at least
five and minimum evaluation weight at least eight.
\end{lemma}
\begin{proof}
Use the initial argument of Proposition~\ref{slack15}
through weight seven. The proper tests are now through
rank fifteen, available by Section~\ref{last15}.
The six-label, eight-label and weight-seven contractions
have ranks fourteen, thirteen and thirteen respectively.
\end{proof}

\begin{proposition}\label{small20}
The cases $q\le4$ are impossible.
\end{proposition}
\begin{proof}
At $q\le1$ the two identifications in the proof of
\cite[Lemma~3.2]{Proj} give ranks eighteen and seventeen
with maximum surplus one. Apply $\E(19)$.

\subsection*{The case \texorpdfstring{$q=2$}{q = 2}}
Suppose $q=2$. Then $k\ge15-h\ge13$, $c\le11$ and
$w=2k+1+\delta(U)\le2k+6$. The argument of
\cite[Proposition~3.1]{Inc} has the following form here.
Any further quotient of rank $l\ge2$ with at most
$2l+7$ labels needs at least $l+10$ directions. Otherwise
the first eleven or fewer weights must sum to at least
twelve by killing the last $l-2$ directions, requiring
total at least $12+2(l-2)$. Thus $10\le c\le11$.
Any subspace of dimension $j\le k-2$ with at least $2j$
labels contains at most $j+c-10$ directions by applying
this observation to the quotient.

Let $s,t,g$ count units, doubles and larger groups.
Let $e$ be the total excess over two in the larger groups,
and put $b=1+\delta(U)-e$. Then
\[
        s=2c-b,\qquad l_0=t+g=k-c+b\le k-4.
\]
The nonsingleton span has rank $l_0-\mu$ and contains
$\epsilon$ units, where $\mu+\epsilon\le c-10\le1$.
Its preimage has slack $b-1-2\mu-\epsilon\ge3$.
Hence $b\ge4$ and this preimage has dimension
$20-c+b-\mu\ge12$. By Lemma~\ref{bound20} its
slack is at least four. Therefore
\[
      \mu=0,\quad 5+\epsilon\le b\le6,\quad
      g\le e\le6-b,\quad t\ge2b-4 .
\]

Choose a local witness identifying $j=b-4$ doubles.
This uses one difference or the two-difference argument
of \cite[Lemma~2.2]{Inc}, with $a\le7$.
All groups have nonempty lists since sizes are at most
three. We reserve the original units, the $j$ identified
doubles as units and one further double. If a unit
is in the nonsingleton span, then $b=6$, $e=0$.
Its unique expression on those doubles uses at least
two of them. Reserve at least one of these, using the
further double if needed. Thus the remaining directions
are independent and span no reserved direction. Solve
on them and pass to the residual affine problem. Its
rank is $l=c+1-b+j=c-3$ with $s+j+2$ exclusions,
a surplus of four. Require two distinct exclusions at
the reserved double, adding one if necessary.

The proper residual surplus is at most
one. In codimension at least two, lift a subspace to the
first quotient. At negative surplus subtract at least
twice the rank removed in solved labels. Otherwise the
direction count there leaves at most one more direction
than the residual dimension, even counting directions
that coalesce separately, and only one double.
In a hyperplane use distance eight, subtracting at least
twice the solved rank plus $e$ from the original count.
This gives $b+2-8\le0$.
Homogenize with one label. The new problem has rank
eight or nine and surplus three. A proper surplus above
one is possible only in dimension $l$, projecting onto
the full residual space, and is then at most three
since the double loses a label. If a proper subspace
attains three, use recognition there and extend, and
otherwise use recognition on the entire list.
This excludes $q=2$.

\subsection*{Four to eight checks}
For $q=3,4$ let $t$ now denote the $(c+2)$nd smallest
weight. Then $t\ge2$ by $c\le8$ and the pencil bound.
Also $12+(k-2)t\le w$. Since $w\le2k+8$ at $q=3$
and $w\le2k+10$ at $q=4$, and $k\ge10,7$ respectively,
we have $t=2$ and hence $c\ge4$.

At $q=3$ this forces $k=13-h$, $w=2k+8$, with
$2c-8$ units and all other groups doubles. For $c\le6$
the projection of the check columns modulo the $c-3$
lightest gives at least thirteen points in a projective
plane, distinct and with no four collinear. Indeed those
$c-3$ weights total at most three. A dependent pair
after projection would lift to weight at most seven
and four collinear points would lift to a pencil of
weight at most eleven. Use \cite[Lemma~7.1]{Proj}.
At $c=7$ there are six units and at least eleven doubles.
Retain ten doubles and apply the six-unit argument of
\cite[Section~8]{Piv} as in \cite[Proposition~4.1]{Res}.
At $c=8$ there are eight units and at least ten doubles,
so use the eight-unit case of \cite[Sections~6 and~7]{Inc}.
Both use only the support bounds, distinct directions,
girth and the choice of targets by requiring up to three
additional nonzero values locally. The local rank is at
most ten and slack three permits this after simplifying
parallel labels. Each discarded list has size at least
three. In the branches reaching the respective
integer certificates, the lower bounds of $388$ and
$93$ apply to the targets chosen in those proofs.

At $q=4$ there are at least eleven directions.
Let $s$ count units and $e$ be the excess over
two in the larger groups. The weight tests give
\[
        s\le2c-8,\qquad 2(k+c)-s+e\le2k+10.
\]
If $c=4$ there are at least nine doubles and no group
above size four. Use the nine-column test as in
Proposition~\ref{profiles15}. For $c=5$ there are at least
twelve directions, $s\le2$, $e\le s$.
Use the four tests of \cite[Section~5]{Inc}.
At zero units identify three of at least twelve doubles
to get $F_0$. For one unit identify two of at least ten
doubles to get $F_1$. At two units use $F_2$ with nine
doubles, or $F_3$ by identifying an entire triple when
there are only eight doubles and two triples. The
identifications are justified as there by
\cite[Lemma~2.2]{Inc} and the two-dimensional contraction
for a triple. The ten-pair argument uses the high-rank
slack from Lemma~\ref{bound20}. Its rank-five and
rank-six slack-four exclusions, with three pairs added,
can be justified here as follows.

For that step take a space of rank five or six with
slack four and three doubles projecting to distinct
directions, with the first two differences spanning an
unmarked two-space. After identifying those two pairs
locally, as in \cite[Lemma~5.1]{Piv}, the affine correction
has rank $l=15$ or $14$, proper surplus at most one,
and total surplus at most three. Simplify repeated affine
exclusions. At total surplus three the third double
still gives two distinct exclusions. Homogenizing gives
rank $l+1$ and total surplus at most two. Proper surplus
above one is possible only in dimension $l$, projecting
onto the full space and omitting the homogenizing label.
It is at most two there since at total affine surplus
three a double loses a label. If the whole list requires
a rank-sixteen test, a proper space of surplus two is
solved first and the witness extended. Otherwise, by
the surplus-one argument of \cite[Lemma~3.1]{Proj},
blocking at total surplus two would give a member of
$\mathcal C_2(16)$. Its double and the homogenizing label
give a triangle, contrary to Lemma~\ref{sixteen}.
This proves the needed exclusion. The rest of the
ten-pair argument uses only the stated slack bounds,
the distinct pair directions and the rank bounds for
the local surplus tests. The short-equation argument of
\cite[Proposition~5.1]{Inc} requires at least three
positions of support on the full set of columns, given
by distinct directions. In particular the sum of the
available sizes minus one per position there is at least
$6+s-e\ge6$ in the short-equation case. Thus the same
integer certificates suffice.
\end{proof}

\section{Six groups in rank four}\label{sixgroups}

We have $q=5$, so $c\le2$ and $k\ge9-h\ge4$.
The total is $w\le2k+12$. At $c=0$ we need $8k$
labels, impossible. At $c=1$ the first two weights
sum to at least eight and $4(k+1)\le2k+12$, leaving
just $k=4$ and five groups of four. At $c=2$ we have
$k=9-h$, and the first four weights sum to at least
twelve. If $k\ge5$ then among the first seven columns
of a parity check matrix there are two dependent
columns. Thus the sixth and seventh weights sum to at
least eight and the seventh is at least four. The
total must be at least $12+3+8+4(k-5)>2k+12$.
Therefore $k=4$, $h=5$, $a=16$ and $w\le20$.
The possibilities at six directions are
\[
 \begin{array}{c|l}
 w&\text{weights}\\ \hline
 18&333333\\
 19&333334\\
 20&134444,\quad224444,\quad233444,\quad
     333335,\quad333344 .
 \end{array}
\]
Indeed the fifth smallest weight is at least three.
If it is three the first four are all three.
If it is four the last two are both four and the
first four sum to twelve.

\begin{lemma}\label{indfour}
There are six directions and every four are independent.
\end{lemma}
\begin{proof}
At five directions any two groups of four support
a weight-eight word, since the directions form a
circuit by distance. At six directions a dependent pair
of parity check columns also gives a word of weight
eight, since no single weight reaches eight and the
largest pair sum is at most eight. We exclude such a word
in either case.

As in Proposition~\ref{eightword}, take the inactive
hyperplane $H$ and the two active groups $A,B$.
The construction of $K$ and the sum $h$ there uses only
girth, proper slack three, slack four in dimension seven
and independence of the two group directions. It gives
a list of $33+1=34$ labels in $H/K$ of dimension sixteen,
with the same proper surplus formula
$6-\delta(F)+\mathbf 1_{h\in F}$ for preimages $F$
inside $H$. The same bounds hold. In the case of
codimension two use $d_2\ge12$.

Here the direction of $h$ modulo $U$ is distinct from
all inactive group directions. Indeed it lies in the
span of the active pair. A third direction there would
allow a pencil on at most $20-9=11$ positions by
annihilating that span. Consequently no two-space with
six distinct directions can occur in the new list.
As in Proposition~\ref{eightword} it would have to
contain $h$ modulo $K$. Its image in $H/U$ of rank two
would need six directions there, whereas there are at
most five. At image rank one, only $h$ could project
nontrivially, again impossible.

After simplification take a smallest space of surplus
three if one occurs. It must be proper. It can occur
only in the triple and pair construction and its
preimage $F$ has slack four and contains $h$.
Adjoining the two merged groups gives a space $S$ of
slack three and dimension exactly $\dim F+2$, since
the full-space case was excluded by the codimension-two
bound. Thus $\dim S\le10$ by Lemma~\ref{bound20},
so the space attaining three has dimension at most five.
At five use recognition. At three or four use the argument
of Proposition~\ref{eightword}. Specifically in $S$ of
dimension $r=8,9$ the weight-eight word restricts to
the five chosen labels. The complementary evaluation
exists by the surplus test on the other $2r-8$ labels
modulo their five companions, as before. It can be
chosen to have no extension by zero outside $S$, since
we have at least two projective choices by the same
leading monomial bound and $2r-8\le10<d_2$.
The two-axis argument of \cite[Lemma~3.1]{Piv}
gives rank $22-r$, total surplus two, and proper surplus
at most two with equality only in dimensions $20-r$
or $21-r$. In that argument the smaller support five
still gives weight at most six when extended with at most
one further position. Apply the surplus test.
Thus if the maximum surplus is three take a witness on
a smallest space attaining it and extend.

If the maximum is at most two, a smallest proper
space attaining two can also be solved by the surplus
test and its witness extended. A remaining obstruction
must be a member of $\mathcal C_2(16)$ by the
surplus-one argument of \cite[Lemma~3.1]{Proj}.
This requires that no simplification reduced the length.
Modulo $U/K$ the space has rank three, with at most
twelve inactive positions from three or four groups,
and the additional $h$. The two largest such groups
together carry at least half the inactive total.
Killing them gives a word of weight at most seven,
contradicting Lemma~\ref{sixteen}. So the list
in $H/K$ is solvable. Lifting and shifting as before
contradicts blocking.

We have therefore excluded five directions and all
dependent pairs in the two-row check matrix. The
complementary columns criterion now gives the claim.
\end{proof}

\begin{lemma}\label{fulltwenty}
The total weight outside $U$ is twenty.
\end{lemma}
\begin{proof}
At $333333$ take one pair difference per group
and use the first assertion of \cite[Lemma~2.2]{Inc}
to identify a pair in each of two groups. The two-row
system with resulting exclusion counts at most $223333$
solves every target by \cite[Lemma~4.1]{Proj}.

At $333334$ choose the group of four and one group
of three. We will identify three members of the four
and two of the three to reach the same conclusion.
Let $X,Y$ be their two spaces of differences, of
dimensions three and two. With $R=\dim(X+Y)$, the
seven labels lie in dimension $R+2$. The number of
marks of $U$ in $X+Y$ is at most zero, two or three
for $R=3,4,5$ respectively. At three any triple and
pair work. At four take a triple in the first group
whose difference plane $L$ misses the one-dimensional
intersection $X\cap Y$. Such a triple exists since
the intersection of all four triple planes is zero.
The three pair directions from $Y$ remain distinct
modulo $L$ and at most two are spoiled. At five, a
mark in either summand cannot spoil a triple with
a pair by girth. Each other mark spoils at most one
choice of the pair. If there are three such marks,
choose the triple plane to miss the $X$-component
of one of them, again leaving a choice.

In the local quotient by these differences the maximum
surplus is at most two. Indeed for a preimage of
dimension at least three adjoin the triple and pair
to get slack at least four before contraction. The
enlarged space is proper since $\dim U=16$. If
contracting three dimensions gives surplus two in
dimension two, this puts eleven labels in dimension
seven, impossible. With only two dimensions contracted
use slack three. After simplifying, the surplus test
applies in all cases. This gives the local witness
and the two-row solution.
\end{proof}

\subsection{The final choice of pivot}

There are five exterior steps, five triangle shifts and
six directions outside the final space. Thus exactly
$1+5+15=21$ labels are used up in the contractions,
including the root. There is no additional label
inside. Each payment accounts for a full final class
and any omission for a singleton class, since the
direction count attains the bound. For a minimal
subproduct of length $m_0$, the polynomial degree
after the root is $m_0-30$, leaving $m_0-35$ payments
after the shifts. Together with $41-m_0$ omissions
these give exactly six. As before prescribe singleton
pivots, continuing also after a payment, until just
one contraction remains. There is always a singleton while a contraction
remains and at most one early singleton payment or
omission is possible, in the case $134444$.
In the geometry we again restore such a singleton.

Consider a successful last contraction. Call a group
split if its labels were at more than one point just
before that contraction. The following fact also
covers groups splitting as $2+2$. For any point in
a split group, some successful last contraction differs
from the specified one. Indeed prescribe that point
as pivot in the same simplified state before the last
contraction. It cannot be an omitted or already paid
label. If it is absorbed we have changed the contraction.
If paid, it must account for a whole final class,
again requiring a different contraction.

\subsection{Last exterior contraction}
We have rank five and twenty-one labels. A successful
center $P$ has weight one. If $R$ off $P$ is another
successful center, it is in some group $G$ modulo $P$.
Modulo $R$, the point $P$ and the five other groups stay
separate and those groups retain their numbers of
points, by independence of every three group directions
modulo $P$. Hence there can be at most one split group
by the preceding pivot observation. Killing any three
unsplit points leaves a pencil on at least twelve positions.
Thus any three unsplit groups have total weight at most
nine. By the five patterns of weight twenty, this requires
$333335$ with five unsplit triples and one split group of
five.

The five points $Q_i$ of weight three form a basis
since a hyperplane containing them all would miss at
most six labels. The six other labels lie on a line
$D$ through $P$. They are distinct. Indeed any alternative
center must also be on $D$, since a point of weight
three cannot be absorbed. So a repeated point on $D$
could neither be absorbed nor be paid for as a whole
class, the other points on $D$ projecting to the same
direction. There has been no singleton payment or
omission since the chosen projection is $333335$.
The five coordinate functionals for the basis restrict
to five distinct projective directions on $D$. None
can vanish on $D$ and no two can be proportional,
since a combination killing $D$ would have weight
at most six.

Return to the contracted fifteen-space $U'$ in the
original list. Identify the three original labels of
one $Q_i$ by contracting their two differences in $U'$.
Some relation among the six line labels lifts to a
vector of $U'$ nonzero modulo those differences.
Otherwise the six labels have rank at most four.
Adjoin that projected lift when solving the local
problem. Every preimage in $U'$ containing the two
differences and of dimension at least three has slack
at least four by adjoining the triple. Thus the maximum
surplus with the added label is at most one, and
$\E(19)$ applies.

The six affine lines to avoid on the two variables
of $D$ have all six directions and cannot be concurrent
by this choice. They leave at least four points free.
Indeed if the maximum concurrency is $3\le b\le5$,
the first $b$ cover $1+4b$ points and each remaining
line adds at most $5-b$. With no triple concurrence
the union has size fifteen. The correction values on
the basis $Q_i$ have lists of sizes at least $4,2,2,2,2$.
Their restrictions to $D$ give the sum of these lists
in five distinct directions, covering at least twenty-three
points. To check this send the missing direction to
$(0,1)$, scale to $(1,t)$ for $t\in\F_5$, and translate
the lists. The four-element list may be taken as
$\{0,1,2,3\}$ with direction $(1,0)$, and the two-element
ones have steps one or two up to sign. The sixteen sums
have minimum size twenty-three, as checked in
\texttt{profiles.py}. Hence the attainable set meets
the set of free points.

\subsection{Last triangle shift}
Here the rank is six and the length twenty-three.
Let $T$ be a successful line. There are at least
three split groups. Otherwise four unsplit points
could be killed to give a pencil of support at most
eleven, since even the four smallest weights sum
to at least twelve.

Any different successful line $T'$ meets $T$. Otherwise
its three distinct points would remain collinear modulo
$T$, contrary to Lemma~\ref{indfour}. Thus $T'$ is
in one of the six planes through $T$ determined by
the groups. The labels remaining in that plane give
one nonempty group modulo $T'$. All five other groups
stay separate, by independence of every three directions
modulo $T$. They therefore each collapse to one direction.
Consequently each of them lies on a line through
$T\cap T'$.

Prescribe a point in any split group $G_i$ as pivot.
A successful alternative line must be in the plane of
$G_i$, since otherwise that point could neither be
absorbed nor paid for as a whole class. Get a center
$O_i$ on $T$ in this way for every split group.
Since a third split group lies on a line through
both of any two such centers, all centers are the
same point $O$. Every split group is on a line through
$O$. The successful alternative in its own plane
must be this line, since it contains at least one
group point and meets $T$ at $O$. Thus if $O$ is
labelled, every split group has weight two, impossible
for three groups. If $O$ is unlabelled each has
weight three. The pattern is then $333335$ or
$333344$. No payment or omission has occurred.

The group in this state is $H^1_7$. Keep two points
on $T$, two in each split group and one in each
unsplit group. There are at least eleven distinct
points left. No triangle remains. Indeed the groups
are on different lines through the unlabelled $O$,
with every three group directions independent modulo
$T$. At each deletion the discarded point sees at
least nine distinct directions, taking just the retained
points outside its own line through $O$. Thus
deletion is injective on $H^1_7$, since a degree-seven
polynomial cannot be divisible by nine distinct
linear factors. A triangle-free list has zero $H^1_7$
by the pivot alternatives. The only possible operation
is paid deletion until the list is empty, where positive
cohomology is zero. This contradiction finishes the
proof of $\E(20)$.

\section{Verification and scope}
The first exclusion of Theorem~\ref{main} follows from
Section~\ref{rankten}, the second from Section~\ref{last15}
and the third from Section~\ref{sixgroups}. The second
exclusion requires the proper-subspace hypothesis.
For example all six points of a projective line block,
so a bound of two on the maximum surplus alone would
not suffice. The matrix problem in arbitrary dimension over
$\F_5$ remains open in this work.

The source archive contains the rank-four elimination,
the power sums for fourteen positions and an enumeration
of the projection profiles. Counting proper projections
at $q\ge2$ under the direction, weight and pencil bounds,
including the seven-column inequality in
\cite[Section~2]{Proj}, gives nine profiles in rank ten,
twenty-four in rank fifteen and $1\,258$ in rank twenty.
The full-space case in rank ten is included in the
cohomological argument. The example checks exhibit
partitions into two bases for every sublist of length
twice the rank on one instance per theorem part. They
evaluate the witnesses directly on matrix inputs, outputs
and extra forms.

As an independent check of the finite proof, another
implementation used interpolation at three normals and
enumerated supports before multiplicities. It found
the same eleven weighted orbits at length sixteen,
under the symmetries of $Q$ and changes of affine origin.
The two values of $(B,J)$ were $(8,0)$ and $(6,10)$.
A separate cochain calculation tested all $11\,476$
six-point sets containing a fixed basis in rank four.
The only nonzero classes invisible on the five-point
restrictions occurred on complementary triangles.
All $6\,912$ extensions by one point off those lines
eliminated this exception.

The Lean~4 ancillary files check projection inequalities,
the final multiplicity patterns, the five-list sumset,
and the counting inequalities for two families of blocks
used in Theorem~\ref{six}. These counting inequalities
are proved for arbitrary finite types under explicit
incidence conditions. The cohomology, geometry, exhaustion
of rank-four configurations and the general quinary
avoidance results are written or computer-assisted
proofs outside Lean.

\subsection*{Replaying the checks}
The table gives the new verification files in the
source archive. The first four require only the Python
standard library or a C++17 compiler. The final two use
Lean 4.19.0, with mathlib for the second one.
\begin{center}
\begin{tabular}{ll}
\toprule
File & Calculation\\
\midrule
\texttt{planes.cpp} & Lemma~\ref{four}, all three searches\\
\texttt{fourteen.py} & Section~\ref{fourteen}, $2\,400$ retained configurations\\
\texttt{profiles.py} & Weight tests and the sixteen sums\\
\texttt{instances.py} & $1\,771$, $496$ and $41$ two-basis partitions\\
\texttt{Arithmetic.lean} & Projection inequalities and sumset sizes\\
\texttt{Blocks.lean} & Incidences on and off a fixed line\\
\bottomrule
\end{tabular}
\end{center}
For the last count, the points outside the chosen line
are the vertices. The sets of the first family are the
outside parts of the meeting lines. Each vertex of one
of these sets has a different vertex of the same colour
in the set, the colour being its projected direction.
Thus the number of ordered pairs of distinct vertices
of like colour is $2B$. For the skew lines take one
class for each projected collinear triple. Within it
choose the two colours of smallest multiplicity, giving
the contribution of that triple to $J$.

The computational results imported from earlier papers
include the plane and column bounds of \cite{Small,Proj,Coll,Res}
and the parity check certificates of \cite{Piv,Inc}.
Their separate sources and replay instructions are linked
from the references.

\section*{Contributions}
Nazeeh Abdul-Hadi directed the investigation, specified the
starting reductions at dimension fifteen and required
independent checks and formal verification. OpenAI Codex
developed the proofs, code and manuscript. Separate Codex
sessions reviewed the arguments and replicated calculations
within the project.

\end{document}